\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,textwidth=6.08in,textheight=8.79in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A counterexample to Lyubich's pinching lemma for Jordan curves},
  pdfauthor={James Chang},
  pdfsubject={Pinching and conformal width in a fixed round annulus},
  pdfkeywords={Jordan curve, annulus, conformal modulus, Hausdorff convergence}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\Mod}{mod}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\width}{width}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\dH}{d_{\mathrm H}}

\definecolor{marine}{RGB}{17,78,99}
\definecolor{rust}{RGB}{171,64,24}
\tikzset{
  diagram/.style={font=\small,line cap=round,line join=round},
  detour/.style={draw=rust,line width=1.25pt},
  circlepart/.style={draw=marine,line width=1.25pt},
  guide/.style={draw=black!45,line width=.45pt,densely dashed},
  startpoint/.style={circle,inner sep=0pt,minimum size=4.6pt,
    draw=black,fill=black,line width=.65pt},
  endpoint/.style={startpoint,fill=white},
  direction/.style={-{Stealth[length=5.5pt,width=5pt]}}
}
\newcommand{\hairpin}[2]{%
  \pgfmathsetmacro{\unitR}{#2}%
  \pgfmathsetmacro{\midR}{#2*exp(#1)}%
  \pgfmathsetmacro{\outerR}{#2*exp(2*#1)}%
  \pgfmathsetmacro{\gap}{deg(#1)}%
  \draw[circlepart] (\gap:\unitR) arc (\gap:360:\unitR);
  \draw[detour] (0:\unitR) -- (0:\outerR) arc (0:180:\outerR)
    -- (180:\midR) arc (180:\gap:\midR) -- (\gap:\unitR);
}

\begin{document}
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\title[A counterexample to Lyubich's pinching lemma]
  {A counterexample to Lyubich's pinching lemma\\ for Jordan curves}
\author{James Chang}
\date{}

\begin{abstract}
We disprove Lemma~A.3 of M.~Lyubich's \emph{Dynamics of quadratic
polynomials, I--II} (1997). In a fixed round annulus we construct
Jordan curves of vanishing width with uniformly positive modulus
on both sides. Two points coalesce while the two arcs between them
each retain asymptotically the full diameter of the curve. In the
Hausdorff limit the curve is a circle and the arcs overlap along a
semicircle.
\end{abstract}
\maketitle

\section{Pinching and width}\label{sec:statement}

Two nearby points on a circle cut off a short arc. We replace it by
a detour that travels halfway around the circle and doubles back
within an arbitrarily thin band (Figure~\ref{fig:sequence}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[diagram]
  \tikzset{detour/.append style={line width=.9pt},
    circlepart/.append style={line width=.9pt}}
  \foreach \pos/\tval in {0/0.30,3.96/0.15,7.55/0.05}{
    \begin{scope}[xshift=\pos cm]
      \hairpin{\tval}{.94}
      \node at (0,-1.32) {$t=\tval$};
    \end{scope}
  }
  \begin{scope}[xshift=10.94cm]
    \draw[circlepart] (0,0) circle (.94);
    \node at (0,-1.32) {$\T$};
  \end{scope}
\end{tikzpicture}
\caption{Three curves and their limit, the unit circle $\T$, at the same scale.}
\label{fig:sequence}
\end{figure}

For a Jordan curve $\Gamma$ and $0<k<1$, Lyubich
\cite[p.~286]{L} defines
\[
  \xi_k(\Gamma)=\inf\bigl\{|p-q|:
      \min\{\diam H,\diam C\}\ge k\diam\Gamma\bigr\},
\]
where $p,q$ range over distinct points of $\Gamma$ and $H,C$ are
the two closed arcs joining them. Taking closures leaves the diameters
unchanged. The curve is \emph{$(k,\varepsilon)$-pinched} if
$\xi_k(\Gamma)<\varepsilon$.

For $A=A(r,R)=\{z\in\C:r<|z|<R\}$ we set $\Mod A=\log(R/r)$.
The width \cite[p.~284]{L} is the infimum of the moduli of concentric
subannuli containing $\Gamma$, so
\[
  \width(\Gamma\mid A)
    =\max_{z\in\Gamma}\log|z|-\min_{z\in\Gamma}\log|z|.
\]

Suppose $\Gamma$ separates the boundary circles of $A$ and both
components of $A\setminus\Gamma$ have modulus at least $\mu>0$.
Lemma~A.3 of \cite[p.~286]{L} would then give
$\width(\Gamma\mid A)\ge w(\mu,k)>0$ whenever $\xi_k(\Gamma)$
is sufficiently small. We give a counterexample for every $\mu$ and $k$.

\begin{theorem}\label{thm:main}
For each $\mu>0$ there is a fixed round annulus $A$ and a family of
essential Jordan curves $\Gamma_t\subset A$, $0<t<1/2$, with both
complementary moduli at least $\mu$ and
\[
   \width(\Gamma_t\mid A)=2t,\qquad \diam\Gamma_t=2e^{2t},\qquad
   \xi_k(\Gamma_t)<t\quad (0<k\le e^{-2t}).
\]
\end{theorem}

\section{The hairpin construction}\label{sec:construction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $L=\mu+1$ and take $A=A(e^{-L},e^L)$. Use coordinates
$(\theta,s)$ with $z=e^{s+i\theta}$. For $0<t<1/2$, take the
polygonal path with successive vertices
\begin{equation}\label{eq:lift}
 (0,0),\quad (0,2t),\quad (\pi,2t),\quad (\pi,t),\quad
 (t,t),\quad (t,0),\quad (2\pi,0).
\end{equation}
Its image $\Gamma_t$ consists of two arcs (Figure~\ref{fig:lift}).
The detour $H_t$ starts at $p=1$, follows a radius out to $e^{2t}$,
and traverses the upper semicircle to $-e^{2t}$. It turns inward
to $-e^t$, returns clockwise at radius $e^t$ to angle $t$, and drops
radially to $q_t=e^{it}$. The arc $C_t$ continues counterclockwise
along the unit circle from $q_t$ to $p$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[diagram]
  \begin{scope}
    \hairpin{0.30}{1.53}
    \draw[guide] (0:\unitR) arc (0:\gap:\unitR);
    \draw[detour,direction] (55:\outerR) arc (55:90:\outerR);
    \draw[detour,direction] (125:\midR) arc (125:90:\midR);
    \draw[circlepart,direction] (235:\unitR) arc (235:270:\unitR);
    \node[startpoint,label={[label distance=1pt]below left:$p$}] at (0:\unitR) {};
    \node[endpoint,label={[label distance=1pt]above left:$q_t$}] at (\gap:\unitR) {};
    \node[rust] at (120:2.42) {$H_t$};
    \node[marine] at (220:1.16) {$C_t$};
    \fill (0,0) circle (1pt) node[below] {$0$};
  \end{scope}
  \begin{scope}[xshift=4.44cm,yshift=-.28cm]
    \pgfmathsetmacro{\dt}{7.15*0.30/(2*pi)}
    \fill[marine!6] (0,-.95) rectangle (7.15,0);
    \fill[marine!6] (0,1.98) rectangle (7.15,2.93);
    \foreach \y/\lab in {0/0,.99/t,1.98/2t}{
      \draw[guide] (0,\y) node[left=3pt,black] {$\lab$} -- (7.15,\y);
    }
    \foreach \x/\lab in {0/0,\dt/t,3.575/\pi,7.15/2\pi}{
      \draw[guide] (\x,0) -- (\x,1.98);
      \draw[black!60,line width=.45pt] (\x,-.88) -- (\x,-.95);
      \node[below,inner sep=1.5pt] at (\x,-.95) {$\lab$};
    }
    \node[above] at (0,2.93) {$s$};
    \node[right] at (7.42,-.95) {$\theta$};
    \node[marine] at (3.575,2.455) {outer collar};
    \node[marine] at (3.575,-.475) {inner collar};
    \draw[detour] (0,0) -- (0,1.98) -- (3.575,1.98)
      -- (3.575,.99) -- (\dt,.99) -- (\dt,0);
    \draw[detour,direction] (1,1.98) -- (1.9,1.98);
    \draw[detour,direction] (2.6,.99) -- (1.9,.99);
    \draw[circlepart] (\dt,0) -- (7.15,0);
    \draw[circlepart,direction] (4.7,0) -- (5.45,0);
    \node[rust] at (1.95,1.485) {$H_t$};
    \node[marine,above] at (5.78,0) {$C_t$};
    \node[startpoint] at (0,0) {};
    \node[endpoint,label={above right:$q_t$}] at (\dt,0) {};
    \node[startpoint,label={above left:$p$}] at (7.15,0) {};
  \end{scope}
\end{tikzpicture}
\caption{The curve at $t=0.30$ and its lift. Both solid dots in the
lift represent $p$. The shaded strips lie in the two round collars.}
\label{fig:lift}
\end{figure}

\emph{Simplicity and winding.}
In \eqref{eq:lift} the horizontal segments lie at distinct heights,
and the vertical segments at $0,\pi,t$ meet only their incident
horizontals. Thus the path is simple. Since $0\le\theta\le2\pi$
and only the last point has $\theta=2\pi$, the exponential identifies
only the two endpoints. The net change of argument is $2\pi$,
so $\Gamma_t$ is a Jordan curve winding once around the origin.

\emph{Width and collars.}
The extreme values of $s$ are $0$ and $2t$, giving width $2t$.
The inner and outer components of $A\setminus\Gamma_t$ contain,
respectively, the round annuli
\[
  A(e^{-L},1) \qquad\text{and}\qquad A(e^{2t},e^L).
\]
Each collar separates the boundary components of the annulus
containing it. By monotonicity the two moduli are at least $L$ and
$L-2t$, respectively. Both exceed $\mu$.

To see the monotonicity, lift an essential inclusion of annuli of
moduli $a$ and $b$ in logarithmic coordinates to a holomorphic map
$F$ from $0<\Re z<a$ into $0<\Re z<b$. Choosing orientations gives
$F(z+2\pi i)=F(z)+2\pi i$. By the Cauchy--Riemann equations the
mean of $\Re F(x+iy)$ over $0\le y\le2\pi$ has derivative $1$ in
$x$. This mean lies in $(0,b)$ for $0<x<a$, so $a\le b$.

\emph{Pinching.}
The outer semicircle in $H_t$ has endpoints $\pm e^{2t}$, and
the whole curve lies in the closed disk of radius $e^{2t}$. Also
$C_t$ contains $i$ and $-i$. Hence
\[
  \diam H_t=\diam\Gamma_t=2e^{2t},\qquad \diam C_t=2.
\]
Thus $p,q_t$ qualify in the definition of $\xi_k$ whenever
$k\le e^{-2t}$. For these $k$,
\[
  \xi_k(\Gamma_t)\le |1-e^{it}|=2\sin(t/2)<t. \qedhere
\]
\end{proof}

For fixed $0<k<1$, the curves are $(k,t)$-pinched for all small $t$
and have width $2t\to0$. Since $\diam\Gamma_t\to2$, the normalized
quantity $\xi_k(\Gamma_t)/\diam\Gamma_t$ also tends to zero.

\section{What happens in the Hausdorff limit}\label{sec:limit}

The proof of Lemma~A.3 in \cite[p.~286]{L} passes to a Hausdorff
limit after uniformizing the ambient annuli. It concludes that the
limit is an analytic Jordan curve, then argues that the pinching
forces the limit to be non-simple. In our example the identity serves
as the uniformization for every $t$, and the curves all pass through
$1$. We can follow the two arcs separately through the limiting step.

Let $\T=\{z:|z|=1\}$ and $\T_+=\{e^{i\theta}:0\le\theta\le\pi\}$.
Write $\dH$ for Euclidean Hausdorff distance. Every point of $H_t$
lies over $\T_+$ at radial distance at most $e^{2t}-1$, and the
outer semicircle projects onto all of $\T_+$. The only part of $\T$
missing from $C_t$ is an open arc of angle $t$. Hence
\[
  \dH(H_t,\T_+)\le e^{2t}-1,\qquad
  \dH(C_t,\T)\le 2\sin(t/4).
\]
In particular $\Gamma_t\to\T$ in Hausdorff distance. The arcs
intersect only at $1$ and $e^{it}$ for each $t>0$. Consequently,
\[
  \lim_{t\downarrow0}(H_t\cap C_t)=\{1\},
  \qquad
  \Bigl(\lim_{t\downarrow0} H_t\Bigr)
  \cap\Bigl(\lim_{t\downarrow0} C_t\Bigr)=\T_+.
\]
The two passes of the detour and the upper portion of the retained
arc occupy the same semicircle in the limit. This is how both arcs
can keep their diameters while the limiting set remains simple.

On $\T$ the shorter arc between any two points has diameter equal
to their chord length. Thus a pair qualifies for $\xi_k(\T)$ exactly
when its chord has length at least $2k$. In particular,
\[
  \lim_{t\downarrow0}\xi_k(\Gamma_t)=0
  \qquad\text{and}\qquad \xi_k(\T)=2k
  \quad (0<k<1).
\]

\subsection*{Keeping the order of traversal}
Uniform control of a parametrization would prevent the two long arcs
from overlapping in this way.

\begin{proposition}\label{prop:order}
Let $f\colon\T\to\Gamma$ be a homeomorphism and set
$\delta=\max_{u\in\T}|f(u)-u|$. Then
\[
  \xi_k(\Gamma)\ge k\diam\Gamma-4\delta
  \qquad (0<k<1).
\]
\end{proposition}

\begin{proof}
Take any qualifying pair $p=f(u)$, $q=f(v)$ and let $I$ be a
shorter arc of $\T$ from $u$ to $v$. Since $f(I)$ is one of the two
arcs from $p$ to $q$,
\[
 k\diam\Gamma\le\diam f(I)\le\diam I+2\delta
   =|u-v|+2\delta\le |p-q|+4\delta.
\]
Take the infimum over the pairs.
\end{proof}

For $\Gamma_t$ take $k=e^{-2t}$ in Proposition~\ref{prop:order}.
Theorem~\ref{thm:main} gives $4\delta>2-t$. Thus no choice of
homeomorphisms $\T\to\Gamma_t$ can converge uniformly to the identity.

\subsection*{Scope}
Lyubich invokes Lemma~A.3 at the end of the proof of Theorem~III
\cite[p.~235]{L}. Our counterexample concerns the geometric lemma
as stated. Whether the specific curves used there admit the required
bound is a separate question.

\subsection*{Disclosure}
The author used OpenAI Codex to develop the exposition of the
hairpin construction, derive the estimates, and prepare the figures.

\end{document}